\documentclass[11pt,a4paper]{amsart}
\pdftrailerid{}
\usepackage[margin=2.6cm]{geometry}
\usepackage{amsmath,amssymb,lmodern,microtype,tikz}
\usetikzlibrary{arrows.meta}
\definecolor{Ink}{HTML}{1B3143}
\definecolor{Ocean}{HTML}{00686A}
\usepackage[colorlinks=true,linkcolor=blue!60!black,urlcolor=blue!60!black,citecolor=green!40!black]{hyperref}
\hypersetup{pdftitle={Critical geometry and entropy of near-optimal tours},pdfauthor={Jack Kenter},
 pdfsubject={Counting near-optimal directed tours. Version 1.},
 pdfkeywords={asymmetric traveling salesman problem, random assignment, entropy, near-optimal tours}}
\newtheorem{theorem}{Theorem}
\title{Critical geometry and entropy of near-optimal tours}
\author{Jack Kenter}
\address{Independent Researcher}
\email{jackkenter.research@gmail.com}
\urladdr{https://orcid.org/0009-0006-9524-3903}
\date{January 1, 2027. Version 1. Preprint. Not peer reviewed.}
\begin{document}
\begin{abstract}
Give each directed arc between $n$ cities an independent exponential
cost of mean one. How many tours cost nearly as little as the best tour?
We first pay enough to break each short cycle of the cheapest assignment.
A permutation that breaks all those cycles can still consist of several
trips. We prove a conditional counting theorem for the cost of joining them.
Assuming a limit for the number of cheap assignments in an independent
array, the single-tour requirement subtracts $\tfrac12\log n$ from the
leading logarithm of the count above threshold. This determines the
minimum tour cost relative to the cost of breaking the short cycles, on
the scale $(\log_2 n/n)^{3/2}$. Above threshold we can retain nearly the
full rate even for tours differing pairwise on the order of
$\sqrt{n\log n}$ arcs. The proof selects a common set of cities and
averages a joining test over the family. It uses structural estimates
from two preprints on random tours. A separate assignment theorem
supplies the counting hypothesis.
\end{abstract}
\maketitle
\raggedbottom\emergencystretch=2em
\section*{The threshold}

Give every city one outgoing and one incoming arc. We have made an
\emph{assignment}, but we may have planned several separate round trips.
To obtain a tour we must break every short cycle in the cheapest
assignment. Is it enough to pay for these breaks?

\begin{figure}[!ht]
\centering
\begin{tikzpicture}[x=1.55cm,y=1.24cm,>=Stealth,font=\small,
 city/.style={circle,draw=Ink,inner sep=0pt,minimum size=5.9mm},
 path/.style={->,line width=.75pt,Ink},
 changed/.style={->,densely dashed,very thick,Ocean}]
\foreach \r/\lab in {1/{Original assignment},2/{Short cycles broken},3/{One tour}}{
 \node[anchor=east] at (.45,-\r) {\lab};
 \foreach \v in {1,...,6} {\node[city] (a\r-\v) at (\v,-\r) {\v};}}
\foreach \i/\j in {1/2,3/4,5/6}{
 \draw[path] (a1-\i) -- (a1-\j);
 \draw[path] (a1-\j) to[bend left=40] (a1-\i);}
\foreach \r in {2,3}{
 \foreach \i/\j in {1/2,2/3,4/5,5/6}{\draw[path] (a\r-\i) -- (a\r-\j);}}
\foreach \i/\j in {3/1,6/4}{\draw[changed] (a2-\i) to[bend left=29] (a2-\j);}
\draw[changed] (a3-3) -- (a3-4);
\draw[changed] (a3-6) .. controls +(0,-.8) and +(0,-.8) .. (a3-1);
\end{tikzpicture}
\caption{Six cities, with a cutoff of three for this example.
None of the original two-cycles survives the middle row. Yet two trips
remain. Exchange the destinations of cities 3 and 6 (dashed arrows)
to join the trips. The cutoff here is illustrative, not the asymptotic
cutoff evaluated at six.}
\label{fig:join}
\end{figure}

We can also price Figure~\ref{fig:join}. Give the original arcs cost 1
each, the four new arcs of the middle row cost 2 each, the arc $6\to1$
cost 5, and all others cost 20. Below 20, cities 1 and 5 have no choice.
The choice of destination at 6 then forces the remaining arcs: destination
5, 4 or 1 gives the top, middle or bottom row, respectively. The cheapest
assignment costs 6, breaking the original two-cycles costs 4 more, and
requiring a tour adds another 2.

Our result measures how many choices we lose by insisting on a single
trip. For example, at a
budget where the assignments that break the short cycles number
$n^{1+o(1)}$, the tours number $n^{1/2+o(1)}$. These are exponents
in probability, under the counting hypothesis below.
We count tours at a common price, rather than requiring a prescribed
number of changes from the best tour.

Take an $n$ by $n$ array of independent rate-one exponentials, including the diagonal. Write $E$ for total cost and $\Delta$ for the number of differing rows. Use natural logs except in $L=\lceil\log_2 n\rceil$. Put
\[
 w=\log L,\quad D=\sqrt{nL},\quad t=(L/n)^{3/2},\quad R=1/(nt),\quad
 r_1=\lfloor\sqrt n/L^{1.23}\rfloor.
\]
Let $M$ minimize assignment cost before naming the columns. Name column $M(i)$ by $\pi(i)$ for an independent uniform permutation $\pi$. The labelled array still has product law: conditional on the array the relabelling is uniform. We compose maps from right to left. Assignment $P$ represents $\pi M^{-1}P$; a tour means one cycle. Write $Z$ for the minimum tour cost.

For each cycle of $\pi$ shorter than $r$ require at least one of its rows to omit its match in $M$. Write $U_r$ for their union, $Q_r$ for the minimum assignment under these clauses and $A_r$ for its cost. Set $U=U_{r_1}, Q=Q_{r_1}, A=A_{r_1}$. The clauses include one-cycles: a diagonal entry may occur in an
assignment, but not in a tour for $n>1$. Every tour satisfies the clauses, so $Z\ge A$. D'Ambrosio \cite[(1), \S5]{D} finds a tour within $O(t)$ of his two-round clause optimum with high probability. Our baseline $A$ uses only the original cycles. We seek the threshold constant and the number of tours above it.

The gap from the \emph{unrestricted} assignment is larger:
$n(Z-E(M))$ has a nondegenerate limit \cite[Theorem~1]{gap}.
We subtract the price of the short-cycle clauses before zooming in.
Shkrob \cite[Corollary~1.4]{S} counts assignments at fixed positive
slack; Nie \cite[Theorem~1.1]{N} studies costs at prescribed
disagreement for undirected tours. Here we count directed tours
at a shrinking excess cost.

\textbf{Fresh-count hypothesis (F).} For every fixed $y>0$ in a fresh product array,
\[
 L^{-1}\log\#\{P:E(P)\le E(M)+yt\}\ \xrightarrow{\Pr}\ s(y),
\]
where $s$ is continuous, strictly increasing and unbounded on $[0,\infty)$ with $s(0)=0$. Set
\[
 \begin{gathered}
h=(\log 2)/2,\qquad y_*=s^{-1}(h).
 \end{gathered}
\]

The proof uses structural estimates from \cite{K,D}, specified below,
in addition to (F).

\begin{theorem}Assume (F). In probability,
\[
 \frac{Z-A}{t}\longrightarrow y_*,\qquad
 \frac1L\log\#\{\tau\text{ tour}: E(\tau)\le Z+yt\}
 \longrightarrow s(y_*+y)-h\quad(y\ge0). \tag{1}
\]
The second convergence is uniform on each fixed compact interval. More precisely, below $A+y_*t$ by any positive fixed multiple of $t$ there are no tours with high probability. For fixed $y>y_*$ the log-count through $A+yt$ divided by $L$ tends to $s(y)-h$. For each fixed positive loss in this last exponent, one can insist on \textbf{pairwise} distance at least $\rho D$ rows for some fixed $\rho>0$ depending on $y$ and the loss. There is no assertion at the exact deterministic threshold relative to $A$.\end{theorem}

\textbf{Specialization.} For a fresh array I proved in \cite[Theorem~2]{T} that
\[
 \frac{\log\#\{P:E(P)-E(M)\le u^3\}}{nu^2}
 \xrightarrow{\Pr} 3(c/4)^{1/3},\qquad c=\zeta(3)/9,
\]
for deterministic $u\to0$ with $nu^2\to\infty$. For fixed $y>0$ take $u=y^{1/3}\sqrt{L/n}$. Then $u^3=yt$ and $nu^2=y^{2/3}L\to\infty$. Thus, on this companion input, (F) holds with $s(y)=3(c/4)^{1/3}y^{2/3}$ and $y_*=(h/s(1))^{3/2}$. The transfer under (F) needs no rate. Neither the coefficient nor a limiting distance curve about the winning tour is independently established here.

\textbf{Structural inputs.} We use the following results of the companion paper \cite{K}, independently of its tour theorems. Process the cycle sets in increasing length, breaking ties randomly. In each set choose a row minimizing the ordinary cost increase for deleting its current match (ties by row index). Replace that cell by $b+\operatorname{Exp}(1)$ independently, $b=10^6 L^2/n$. By Lemma~3.1, through $5L$ such bans even a prescribed row of any matching admits a cycle exchange avoiding the bans in its new edges with new cost at most $b/2$, with high probability. Thus entries of assignments within $O(t)$ of a filled minimum cost at most $b/2+O(t)<b$.
By Proposition~4.1, with high probability simultaneously at every prefix the ordinary optimum is the original clause optimum at unchanged cost, omits the chosen original matches and differs from $M$ in $O(\sqrt n L\sqrt w)$ rows. At a prefix chosen by lengths alone the filled array, lengths and future sets are within $o(1)$ total variation of a fresh array independent of the lengths and, given lengths, uniform disjoint future sets on all rows. This excludes the past sets. By \cite[\S5.1]{K} on a common event $G$ of probability tending to one there are at most $4L$ clauses and $\mathbb E[{\bf1}_G(A-A_a)]\le C/(na)$ for $L^2\le a\le r_1$. We also use the fresh local count of \cite[Lemma~8.2]{K} at fixed cost multiplier $z$: its proof allows any fixed multiplier, changing only the constants.

The other input is D'Ambrosio's high-probability paper~\cite{D}. We
use its tree law, auxiliary switches and permutation estimates. Its
joining conclusion (12) requires $n^2$ trials. Just above our threshold
there may be far fewer. We use the estimates for one trial and for
a pair inside that proof, then give a different argument for retaining
enough trials.

\paragraph{Why half a logarithm?}
After revealing the short cycles, a given assignment passes the remaining
tour test with probability at most $n^{-1/2+o(1)}$. Section~1 counts
all candidates and uses that upper bound. Since $\log n/L\to\log 2$,
this costs $h$ in the exponent per unit of $L$. To show we lose no more,
we must address dependence: two assignments may fail because of the
very same short loop. Section~2 finds many assignments that differ
within one small set of cities. Section~3 reduces the tour test to that
set. Section~4 first reveals the short loops that could spoil many
tests together, then counts the tours among the surviving candidates.

\section{Upper count, including all choices of witnesses}

First fix $y>0$. For every $\eta>0$, with high probability the number of assignments satisfying all original clauses through $r_1$ and costing at most $A+yt$ is at most
\[
 \exp((s(y)+\eta)L). \tag{2}
\]
Counting only those respecting the witnesses attaining $A$ would not prove (2).

Take $a=\lfloor\alpha R\rfloor$, $b'=\lfloor BR\rfloor$ with $0<\alpha<1<B$ fixed. Choose a small $\delta>0$ with $s(y+\delta)<s(y)+\eta/2$. By the price bound in \cite[\S5.1]{K} and Markov, the event $A>A_{b'}+\delta t$ has arbitrarily small limiting upper probability by taking $B$ large. Discard it. Every assignment being counted agrees with $Q_{b'}$ throughout $U_a$ except on an event of probability at most $2(y+\delta)\alpha$: as in \cite[\S12.2]{D}, on each price fiber the original anchor is constant on at most two intervals (best using or avoiding the cell); on each the clauses are fixed, and a nonwinning cell in a competitor through $A_{b'}+(y+\delta)t$ costs at most that allowance in interval length per regime since the two constrained costs have slopes one and zero and the price density is bounded by one. Sum over $n|U_a|$ cells and use $\mathbb E|U_a|\le a$. The sets are independent of the array. By Proposition~4.1 of \cite{K}, $Q_{b'}$ respects the selected bans through $a$.

We may now start at the filled ordinary problem through $a$. Its optimum has cost $A_a$, and no counted assignment uses a filler. At fixed $\alpha,B$ restrict the number of intervening clauses (lengths in $[a,b')$) to at most a constant $k$ and $A-A_a$ to at most $Ct$, losing arbitrarily small probability by the cycle means (the expected number at length $j$ is $1/j$ by counting cycles) and the refresh result. As in \cite[\S5.3]{K}, the following test on the filled matrix and the intervening sets has the fresh product input up to $o(1)$ total variation: forget the earlier sets and resample the intervening ones on all rows, using the original lengths. They can be sampled disjointly. On those sets $M$ agrees with $Q_a$ with high probability by the displacement bound: conditional on lengths and the processed data the remaining sets sample the complement, so the hit probability is $O(kb'\sqrt n L\sqrt w/n)=o(1)$ on the size bounds. Thus for this test use the initial ordinary winner in the filled array as anchor.

At each ordinary minimum, stop if every intervening clause holds. Otherwise branch on a violated clause by deleting any one of its current matches. A targeted assignment follows a branch deleting a match that it omits. Recheck all clauses; at most $k$ steps are possible since every deletion enforces a new clause permanently. Each followed increment, tested by exact exclusion before filling the cell, is between zero and $(C+y)t$. The terminal ordinary minimum is at least $A_{b'}$ in the true experiment, since its bans enforce the earlier clauses and it satisfies the band. Thus all targeted assignments following that path lie within $(y+\delta)t$ of the terminal minimum. Fill the new bans as in the refresh result, using independent fillers per step. Simultaneous cheap repair ensures low ordinary optima avoid all fillers, before and after the fresh replacement. The followed assignments themselves avoid every filled cell.

Here a reverse bound costs only a \textbf{constant}. For one step at a fixed row, sum over all $n$ possible selected columns and integrate the old price. It lies in an interval of length at most $(C+y)t$ below its break-even price, since this is a deletion of a used cell at that increment. Its density is at most one and replacement costs at most $e^{b}$ in density, $b=10^6 L^2/n$. Sum over at most $kb'$ possible rows. Discarding all other tests gives an output submeasure dominated by
\[
 kb'n(C+y)t e^b
\]
times the fresh law, as in \cite{D} \S6. This estimate can be iterated: retain only the tests of current selection and small ordinary deletion increment, with all possible rows in the fixed band sets, summing over histories. No claim about the law conditional on a particular history is needed. Through depth $k$ the total domination factor is bounded in terms of $\alpha,B,k,C,y$. The ordinary count input therefore bounds \textbf{every} such terminal count by $\exp((s(y+\delta)+\eta/4)L)$ with high probability. For the number of eligible paths use the same bound with test function one: its expectation on the fresh experiment is bounded, so with high probability their number is at most $\exp(\eta L/4)$. Both are probability tests transferred back by total variation, not transfers of unbounded expectations. This proves (2) by making the discarded probabilities arbitrarily small, first choosing $B$ large and $\alpha$ small, then $k,C$ large, before the $n$ limit.

\paragraph{The tour test.}
To \emph{erase} a set of cities, follow the arrows from each remaining
city to the first remaining city reached. This gives a permutation of
the remaining cities. It preserves the cycle count exactly when no
cycle lies entirely in the erased set. For instance, in the middle row
of Figure~\ref{fig:join}, keeping only cities 1 and 2 would appear to
give one tour: it hides the whole trip through 4, 5 and 6.

Now fix the array and all the original cycles shorter than $r_1$, with union $U=U_{r_1}$. The rest is uniform on $N=n-|U|$ points conditional on minimum length $r_1$. For a fixed assignment an internal cycle on $U$ makes success impossible. Otherwise erase $U$, obtaining the residual permutation times a fixed multiplier (follow the known strings to the first exit, \cite{D} \S5). Under unrestricted uniformity its probability of a single cycle is $1/N$. Conditioning costs at most $2r_1$ in probability ratio by \cite{D} p. 31. On $|U|=o(n)$ this gives
\[
 2r_1/N=\exp((-h+o(1))L).
\]
Use (2) as an event on the array and exposed cycles only, without conditioning the order on any of the proof's auxiliary successes. Markov's inequality proves nonexistence for $s(y)<h$ and the required upper exponent for $s(y)>h$.

\section{Compressing the family into a common tree region}

Fix $z>0$ with $s(z)>h$; write $\eta>0$ for a small exponent loss. Start with all ordinary assignments within $zt$ of the optimum in the filled matrix through $r_1$. By (F) and the refresh result, with high probability these number $\exp((s(z)+o(1))L)$, avoid the fillers, satisfy the clauses and have true costs at most $A+zt$.
For the tree estimates we work in a fresh array. We transfer events
about the entire family by Proposition~4.1 of \cite{K}, never a
conditional tree law given the history of the bans.

Index rows by their optimal columns. Each assignment consists of identity steps, tight tree-parent steps and nontight jumps. Its jump set determines it because the tight bipartite graph is a tree. Here we use \cite{D} \S3: delete a fixed row and take the tree on columns from the rectangular problem, rooted at the column taken by the restored row. Tight edges subdivide the tree with one row per edge and attach the restored row at the root. Given tree, labels, potentials and row heights, nontight slacks are independent shifted exponentials and sum over the assignment to its excess. On good potentials (probability $1-o(1)$), the tree for each root is given by independent successors conditioned to reach it; each other lower-half rank has transition probability at least $1/(3n)$. The sum over roots of root probability divided by conditioning probability is at most $5n$.

\textbf{Uniform union bound.} With high probability for every $1\le q\le n^3$, the union of the jump sets of any $q$ such assignments has size at most
\[
 C q^{2/3}L. \tag{3}
\]
Each individual assignment moves $O(D)$ points and the ancestor closure of its moved points has size $O(D)$ by Lemma~8.2 of \cite{K}. Compare the single-assignment count in \cite[\S3.4, (2)]{D} and the distinct-chord counts in \cite[Lemma~4, (11)]{DM} and \cite[\S6.2, (6.2)]{DE}. For uniformity in $q$ we count sets of $j$ distinct jumps without recording which assignments use them; a fixed list moment alone would not suffice. All tails must belong to the union $S$ of ancestor paths from the heads, including the root, and the sum of the $j$ slacks is at most $qzt$.

In the independent successor model for a fixed root on D'Ambrosio's good potentials, expose the ancestors of any $j$ starts, stopping each launch on reaching an old vertex, the root or a repetition. Then
\[
 \mathbb E|S|^j\le(C\sqrt{nj})^j.
\]
Indeed for $u\ge C\sqrt{nj}$ the tail is bounded by $C e^{-c u^2/n}$. As in Lemma~8.2 of \cite{K}, reaching $u$ vertices requires at least $u-1$ fresh queries with at most $j$ hits. Except with probability $e^{-c u}$ the first half has at least $c'u$ lower-half draws by D'Ambrosio's mixture coins, using dummy coins if stopped. At most $j$ hits leaves at least $c''u$ distinct lower-half points. Each next query has probability at least $c'''u/n$ of hitting them. A binomial lower tail proves the bound (continue with hits after stopping); integrate and use the elementary gamma moment estimate. If $C\sqrt{nj}\ge n$ the moment bound is trivial.

Conditional on the actual tree, labels and heights, the joint cost test for any genuine list costs at most $(qzt)^j/j!$ by the independent slack densities. Sum over $n^j$ ordered head lists (repeats allowed) and at most $|S|^j$ tail lists. Divide by $j!$ for ordering the distinct jumps. Drop tree conditioning only in this structural sum, paying D'Ambrosio's $5n$ integrated root factor. The expected count on good potentials is at most
\[
 5n\frac{n^j(C\sqrt{nj})^j(qzt)^j}{(j!)^2}
 \le 5n\left(\frac{C' q L^{3/2}}{j^{3/2}}\right)^j .
\]
Sum above a sufficiently large multiple of $q^{2/3}L$ and over $q\le n^3$. Pay the potential exception only once. This proves (3).

\textbf{Pin the rare jumps.} In the uniform measure on the finite cheap family let $p_e$ be the frequency of jump $e$. Draw $q$ independent members. By (3), at most $C' q^{2/3}L$ jumps have $p_e\ge1/q$, by taking the expected size of their union. If $B$ is the jump union of $q_0$ independent members then
\[
 \mathbb E\sum_{e\notin B} H_2(p_e)
 =\sum_e (1-p_e)^{q_0} H_2(p_e)
 \le o_{q_0\to\infty}(1)L+o_n(1),
\]
where $H_2$ is binary entropy in nats. Indeed for $2^{-j-1}<p_e\le2^{-j}$ the bound is $CL(j+1)2^{-j/3}\exp(-q_0 2^{-j-1})$ while $2^{j+1}\le n^3$. The remaining frequencies at most $2n^{-3}$ contribute $O(\log n/n)$ over all cells. Use summability then let $q_0$ grow. Thus for some fixed $q_0$ and some draw the entropy of the pattern outside $B$ is at most $\eta L$ by subadditivity. Pin a most frequent pattern, losing at most a factor $e^{\eta L}$ since its probability is at least the exponential of minus the entropy. All remaining jumps lie in the union of the $q_0$ sample jump sets and one representative's. Every moved vertex is therefore in a common ancestor-closed set $W_0$ of size $O(D)$ consisting of $O(L)$ successor paths, by the individual closure bound. This includes any \textbf{common} deviations from $Q$.

\textbf{Restrict and separate.} With high probability $|U|\le Cw r_1$. The number of distinct cells outside $Q$ used on $U$ by any clause-feasible assignment through $A+zt$ has expectation at most $2nzt\,\mathbb E|U|=O(L^{0.27})$ by the two-interval argument of \S1, now at cutoff $r_1$. With high probability this is $o(L)$, hence we may pin the restriction to $U$ at a loss $\exp(o(L))$ by encoding the subset of new cells. Retain one permutation sign in fixed unlabelled coordinates, losing at most a factor two. Also with high probability the maximum number of cheap assignments in a ball of $\rho D$ rows about a cheap member is at most $\exp(\eta L)$ for some fixed $\rho>0$. Indeed take the tuple order in Lemma~8.2 of \cite{K} so large that $q\eta>C+2$ with its first-count constant $C$, then choose $\rho$ as there and use that on a fresh good event the expected count (with event indicator) of cheap ordered $(q+1)$-tuples within $\rho D$ of their first member, repetitions allowed, is at most $e^{(C+1)L}$ with $C$ independent of $q$; apply Markov to the $q$th power of the largest such count. Greedily keep a separated family $\mathcal H$ with
\[
 \log|\mathcal H|\ge (s(z)-2\eta-o(1))L .
\]
All these choices are made without the residual order. Decrease $\eta$ so the right-hand coefficient exceeds $h$.

Let $W=W_0\setminus U$. It has size between $\rho D$ and $C D$ since two members differ only there. For any center $P\in\mathcal H$ the right multipliers $P^{-1}P'$ for $P'\in\mathcal H$ are even, supported on $W$ and have $O(L)$ nontrivial cycles: each alternating cycle requires a jump from one member or the other. On all but $O(L)$ rows of $W$ the choices for a multiplier are the identity and a \textbf{common injective alternative} $f$ (for this center). To check this, exclude all possible jump tails. Else a row uses its own column or its parent in the $Q$ coordinates. In the forest $W_0$ only $O(L)$ columns have two or more children, and the sum of their child counts is $O(L)$, since it is a union of $O(L)$ upward paths. Exclude all incident rows at these columns and at columns taken by jumps of $P$, and the root row. Each remaining alternative column is incident to at most two tight rows of $W_0$, one already using it in $P$. All columns in $W_0$ are assigned inside $W_0$. Thus at most one other row can offer this alternative. Apply $P^{-1}$ to identify its row label. On rows where the alternative is never used one may use the same rule when the image is in $W$, or complete the injection as specified below.

In general keep the injection only where a nonidentity choice actually occurs. Complete on unused rows by matching into the unused targets, forbidding the diagonal: for at least two rows Hall's condition follows because two distinct rows together allow all targets. If a single remaining row has only itself left, add it to the exception set. Write $\mathcal B$ for all exceptional
rows, including the exclusions above. This also works after any further restriction to a subfamily agreeing with the center on more rows, on the corresponding smaller ground set.

\section{Project the order and raise the minimum cycle length}

The family and its tree are selected using only the unlabelled prices, fillers and exposed original cycles. We check two requirements before testing the residual order.

\par\smallskip\noindent (i) All these assignments have no cycle internal to $U$ with high probability. The graph of original entries at most $b=10^6L^2/n$ has maximum degree $O(L^2)$ with high probability. Given the unlabelled costs and lengths, $U$ is uniform of its size. Thus the chance of a cheap off-matching edge from $U$ to $M(U)$ is $O(L^2(wr_1)^2/n)=o(1)$ on the size bound. All entries used by the family are cheap by the cheap exchange bound. An internal cycle of unchanged edges would violate a clause.
\par\smallskip\noindent (ii) There are auxiliary switches of \cite{D} \S7.6 in the filled tree avoiding $U$ and \textbf{all} $W_0$. For this requirement do not assert independence of $U$ from the refreshed matrix. Condition on $U$ alone, which is independent of the original array; $|U|\le\sqrt n/L^{1.1}$ on the size bound. Union over all fixed lists of at most $5L$ filled cells with their independent fillers. This costs $\exp(O(L^2))$ including the density comparison. The error bound in \cite{D} \S7.6, $\exp(-\Omega(L^{2.62}))+\exp(-\Omega(n^{1/10}))$, pays for it and already covers every possible $O(L)$-path choice with union of size $O(D)$. Fix the same distinguished row throughout. The switches (permutations of the rows applied on the right of $Q$) are disjoint even-length cycles, each using $O(\sqrt n\,w/L^{1.31})$ rows and costing $O(wL^{1.31}/n^{3/2})$ above $Q$; their common intervals have union of size $\Theta(\sqrt n L^{1.31})$. Fix one collection independently of the center.

Choose $P$ uniformly in $\mathcal H$, with independent randomness. After erasing $U$, its labelled map is the uniform residual permutation times a known right multiplier supported on at most
\[
 \Delta(M,Q)+\Delta(Q,P)=O(\sqrt n L\sqrt w)+O(D)
\]
rows with high probability. Indeed, unchanged rows outside $U$ lead straight to their original images there. For a uniform order of minimum length $r$ on $N$ points, right multiplication by a fixed permutation moving $d$ points changes its law by at most $2rd/(N-1)$ in total variation (\cite{D} (3)). Thus we pay $O(r_1\sqrt n L\sqrt w/n)=o(1)$ for replacing the projection by an independent uniform permutation $\lambda$ with minimum cycle length $r_1$. This replacement is for the joint success test with the center and family, \textbf{not} one error per trial. Right multiplication off $U$ passes through erasure and cannot create internal cycles there.

Set $s_2=\lfloor\sqrt n/L^{0.3}\rfloor$. Expose the cycles of $\lambda$ shorter than $s_2$, of union $U'$. Use \cite{D} \S10 pp. 37--38: with high probability there are $O(w)$ such cycles; $|W\cap U'|\le L^{0.6}$ by the conditional mean $O(wL^{0.2})$; each cycle hits an auxiliary common interval, and no auxiliary switch meets $U'$ twice. The last two error bounds are $O(w e^{-c L^{0.08}})$ and $O(w^3 L^{-0.6})$. Using just the exposed cycles and pre-fixed collection (not the identity of the center), choose one switch per exposed cycle touching it at one point. We also need a spare meeting none of $U'$. Conditional on the
exposed lengths, $U'$ is a uniform set of size $O(w\sqrt n/L^{0.3})$
on the length event. The $\Theta(L^{2.62}/w)$ switches were fixed
before this exposure and use $O(\sqrt n L^{1.31})$ rows in total.
Thus the expected number of their rows in $U'$ is
$O(wL^{1.01})=o(L^{2.62}/w)$. By Markov's inequality a spare exists
with high probability. Fix one. Take the product $\xi$ of the selected switches, either without or with the spare, giving two choices of opposite sign. Each costs $o(t)$ and moves $o(D)$ rows. Since the switches avoid $W_0$ the cost is the same for every member. This cost comparison also holds in the original matrix:
all filled cells lie in rows of $U$, which the switches avoid, and
no family member uses a filler.

Restrict $\mathcal H$ to the class $\mathcal H_P$ agreeing with $P$ on $U'$. There are $\exp(o(L))$ classes: only $L^{0.6}$ relevant rows, each with $O(L)$ possible columns by the jump bound. Since the center is still uniform conditional on the exposed data, with high probability its class loses only $\exp(o(L))$ in size (e.g. discard classes of fraction below $e^{-L^{0.9}}$). Given the class the center is uniform within it. Put $W'=W\setminus U'$, $m=|W'|\asymp D$. The relative multipliers of the class are supported there.

For each spare choice no cycle of $\lambda\xi$ is internal to $U'$ since each exposed cycle has exactly one exit. Its projection to the complement is the unexposed uniform permutation of minimum length $s_2$ times a fixed multiplier supported within $\operatorname{supp}\xi$, by \cite{D} p. 38. Removing that multiplier from the \textbf{law} costs $O(w^2 L^{-1.61})$ in total variation by \cite{D} (3). Here $s_2 m/n\to\infty$; \cite{D} p. 31 gives that every remaining cycle hits $W'$ with high probability and the projection to $W'$ is uniform on a type satisfying \cite{D} (11) with at most $L^5$ cycles, in the sequential sense there. The type and the event of hitting all cycles are invariant under relabeling $W'$. These statements hold in the comparison experiment independently of the center within its class. Here \cite{D} (11) means that for every fixed $v>0$ the sum of $e^{-v j}$ over projected cycles of lengths $j$ tends to zero.

All relative multipliers are even. Thus a compatible projected type has an odd number of cycles. In the actual paired experiment, applying the spare flips parity of the number of cycles, and erasure preserves the number whenever every cycle hits the retained set. It suffices to show \textbf{for each choice separately} that compatible type but too few successes has probability $o(1)$, and take a union bound, including both projection failures. We do not replace the joint law of the two residual orders by two independent copies.

\section{Joining just above the entropy threshold}

Work on a compatible good type, center uniform within the fixed class, and order uniform within type independently. Write $\sigma_i=P^{-1}P_i$ for the class trials restricted to $W'$. Apart from the center they move at least $\rho D$ points. Their common injection and exceptional set $\mathcal B$ of size $O(L)$ are as in \S2. Use D'Ambrosio's complete local observation of all cycles on vertices outside $\mathcal B$ with straight or switched steps, containing at least one switched step, up to a fixed length $k$. For projected order $\gamma$ these steps are $x\mapsto\gamma(x)$ and $x\mapsto\gamma(f(x))$. A regular list consists of disjoint cycles whose vertices and their $f$-images are all distinct.

\textbf{Survival.} For fixed $k$ the total number of observed vertices is tight and the list is regular with probability $1-o(1)$ by \cite{D} \S9.3. A regular list on $j$ vertices has probability at most $C_{k,j}m^{-j}$ by \cite{D} (17), uniformly in the injection.

Here is why averaging over the center matters. Fix an ordered list $V$
of $j$ vertices away from the possible jump tails. At each vertex there
are only two possible columns in absolute coordinates: its own or its
parent's. For a uniform center $P$ in the class let $a_V(P)$ be the
fraction of class members agreeing with $P$ on $V$. Then
\[
 \Pr_P\{a_V(P)<\epsilon\}
 =\sum_{\substack{\text{patterns on }V\\\text{of frequency }<\epsilon}}
      \Pr_P\{\text{$P$ has that pattern}\}
 \le 2^j\epsilon .
\]
We cannot substitute the observed list for $V$ in this inequality:
the injection can depend on $P$. Instead, for each fixed $V$ and $P$
the slot bound above gives probability at most $C_{k,j}m^{-j}$ for
each regular arrangement of cycles and colors on $V$. There are only
a bounded number of arrangements at fixed $k,j$. Multiply by the
indicator $a_V(P)<\epsilon$, average over $P$, and sum over at most
$m^j$ lists. Lists meeting the fixed $O(L)$ possible jump tails
contribute $O_{k,j}(L/m)=o(1)$ by the same slot bound.
Thus for $j\le J$ the probability of a regular observation with fewer
than $\epsilon|\mathcal H_P|$ trials fixing all its vertices is at most
$C_{k,J}\epsilon+o(1)$. Each fixing trial survives: every observed cycle
requires a switched step. Take $J$ large and then $\epsilon$ small at
fixed $k$. No worst-case guarantee for the restrictions of the family
is needed.

\textbf{Private supports.} Discard the center and bin the surviving fixing trials by support size in intervals of width $\rho D/3$. Keep a largest bin. There are only a bounded number of bins. For any two trials in it, the symmetric difference of the supports has size at least $\rho D-|\mathcal B|$: outside $\mathcal B$ they make identical choices wherever their support indicators agree. The difference of sizes is at most $\rho D/3$, so each directed private difference has size at least $\rho D/4$ eventually. Thus each support and both private differences have size at least $\delta m$ for a fixed $\delta>0$ independent of $k,J,\epsilon$.

\textbf{Conditional second moment.} Why may we choose a bin
\emph{after} the observation? Fix the center. Form the size bins of
all noncentral trials first, with one injection, exception set and
observation for every bin. A trial has $O(L)$ nontrivial cycles,
is even, and moves at least $\delta m$ points. A pair in one bin
has the private differences just verified. These are the trial
conditions used in \cite[\S\S9.2--9.5]{D}, not the family size or
the avoidance assumption used for the final joining result there.

In detail, (15)--(16) there condition on the listed cycles being
present. Passing to the \emph{complete} list also excludes all other
observations through length $k$. For a surviving pair the resulting
ratio of joint to product success probabilities in (18)--(19) is,
up to $1+o(1)$, the exponential of the common-pattern sum for lengths
above $k$: the terms through $k$ cancel. The fraction available for
a common step is at most $1-2\delta$ by the two private differences.
For one surviving trial (18) gives a lower bound of order $1/m$.

These relative estimates are uniform at fixed $k,J$ along each
deterministic good sequence of cycle types \cite[pp.~35--37]{D}.
They hold also as the center varies: otherwise select violating
centers, injections, regular lists and trials along a subsequence.
They still satisfy the same cycle, exception and support bounds,
contradicting those estimates. Given the center and complete list,
the retained subset is deterministic. We may therefore sum the
bounds without a union bound over the family or any conditioning
on longer cycles.

Let $X$ count successful trials in this retained bin. On the good observations, given center and list its conditional mean $\mu$ is at least $c_\rho\epsilon|\mathcal H_P|/m$ by (18). This diverges exponentially in $L$, since $\log m/L\to h$. By (19) and \cite{D} pp. 36--37,
\[
 \frac{\operatorname{Var}(X\mid\text{center, list})}{\mu^2}
 \le \frac1\mu+
 (1+o(1))\exp\!\left(\sum_{j>k}\frac{(1-2\delta)^j}{j}\right)-1.
\]
This is the point where mere existence for a family of size $n^2$ would not suffice. Apply Chebyshev to $X<\mu/2$. At fixed $k$ the observation errors can be made arbitrarily small by the choices of $J,\epsilon$ after the $n$ limit; then let $k$ grow. The good-type subsequence argument on p.~31 of \cite{D} applies to these uniform formulas. The event of too few successes in the \textbf{whole} family at a fixed exponent loss does not depend on any truncation parameters. This gives the assertion required at the end of \S3.

All successful tours for a given spare choice use the same auxiliary permutation. Indeed for trial $i$ the tested map before either erasure is $\pi M^{-1}P\xi\sigma_i=\pi M^{-1}P_i\xi$, extending multipliers by the identity: the switches and the relative multipliers have disjoint supports. The resulting tours cost at most $A+zt+o(t)$, and their pairwise distances are unchanged. For every sufficiently small fixed $\eta>0$ the family gives with high probability at least
\[
 \exp((s(z)-h-3\eta)L)
\]
such tours. For the lower count through $A+yt$ take $y_*<z<y$ and then $z\uparrow y$, $\eta\downarrow0$. Together with \S1 this sandwiches $(Z-A)/t$. For fixed $y>0$ sandwich the count through $Z+yt$ by the two deterministic levels $A+(y_*+y\pm\epsilon)t$ for $0<\epsilon<y$. At zero the count is exactly one almost surely. Monotonicity and continuity give uniform convergence on compacts by a fixed finite grid. This proves (1).

\section*{What the count leaves open}
The argument determines the price of joining after the short cycles
have been broken. It does not locate the first tour at a finer scale
than $t$. Nor does the separation bound say how far a typical cheap
tour lies from the winner. The common switches preserve distances
within our chosen family, which need not contain the winning tour.

\section*{Research and writing}
Large language models contributed substantially to mathematical exploration, proof development, drafting and adversarial checking. This preprint has not undergone independent human peer review.

\end{document}